\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{
  pdfauthor={Peter Graham},
  pdftitle={Commuting isometric embeddings without common approximate fixed points}
}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb R}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{Commuting isometric embeddings without common approximate fixed points}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct a nonempty bounded closed convex subset $K$ of a real Banach
space and two commuting isometric embeddings $S,T\colon K\to K$ such that
$\norm{Sx-Tx}=\mathrm{diam}(K)=1$ for every $x\in K$. Hence every point of
$K$ is moved a distance of at least $1/2$ by $S$ or by $T$. This answers in
the negative a question raised by Baillon and recorded by Goebel and Kirk. The
question asks whether two commuting nonexpansive (distance-nonincreasing)
self-maps of such a set must have common approximate fixed points, that is, for
every $\varepsilon>0$ a point that both maps move by at most $\varepsilon$. The
set is built from formal expressions, made from a single symbol by convex
combinations and by two operations that become $S$ and $T$, with distances
defined in stages. The theorem is proved
in Lean.

This work has not yet been reviewed by experts. The proofs, Lean
formalization, code and text were produced by AI models from OpenAI and
Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

Two commuting nonexpansive self-maps of a nonempty bounded closed convex
subset of a Banach space need not have common approximate fixed points, even when
both maps preserve distances. Here nonexpansive means that distances never
increase, and having common approximate fixed points means that, for every
$\eps>0$, some point is moved by at most $\eps$ by both maps. In the example below the set has diameter one
and the two maps send each point to points at distance one from each other,
so at least one of them moves it by at least $1/2$.

A self-map $U$ of a subset $K$ of a Banach space is \emph{nonexpansive} if
$\norm{Ux-Uy}\le\norm{x-y}$ for all $x,y\in K$, and an \emph{isometric
embedding} if equality always holds. An isometric embedding need not be
onto. The points of $F_\eps(U)=\{x\in K: \norm{x-Ux}\le\eps\}$ are the
$\eps$-approximate fixed points of $U$.
Kirk \cite{Kirk} recalls that a single nonexpansive self-map of a
nonempty bounded closed convex subset of a Banach space always has
approximate fixed points. Goebel and Kirk \cite[Problem~(V)]{GoebelKirk} and
Kirk \cite[Question~1]{Kirk} ask whether the same holds for two commuting maps.
The question is due to J.-B.~Baillon.

\medskip
\noindent\textit{Let $K$ be a nonempty bounded closed convex subset of
a Banach space, and let $S,T\colon K\to K$ be commuting nonexpansive
maps. Must $F_\eps(S)\cap F_\eps(T)$ be nonempty for every $\eps>0$?}
\medskip

\begin{theorem}\label{thm:main}
There exist a real Banach space $E$, a nonempty bounded closed convex
subset $K\subset E$ of diameter one and commuting isometric embeddings
$S,T\colon K\to K$ such that
\begin{equation}\label{eq:gap}
  \norm{Sx-Tx}=1\qquad(x\in K).
\end{equation}
Consequently $\max\{\norm{x-Sx},\norm{x-Tx}\}\ge1/2$ for every $x\in K$,
and $F_\eps(S)\cap F_\eps(T)=\varnothing$ for every $\eps<1/2$.
\end{theorem}

Isometric embeddings are nonexpansive, so Theorem~\ref{thm:main} gives a
negative answer to the question (Corollary~\ref{cor:question}). We do not
address Kirk's Question~2 \cite{Kirk}, on pairs in which at least one map $U$ satisfies
$\norm{Ux-Uy}<\norm{x-y}$ whenever $x\ne y$.

The idea is to build $K$ from formal expressions, made from one symbol by
applying symbols $s$ and $t$, which will become $S$ and $T$, and by taking formal
convex combinations. We do not ask $s$ or $t$ to commute with convex
combinations, since the resulting map would then be affine. Goebel \cite{Goebel}
notes that two commuting nonexpansive self-maps of a nonempty bounded closed
convex set have common approximate fixed points when one of them is affine.

The distance between two expressions is the largest difference between their
values under a family of functions into $[0,1]$. Each function turns formal
convex combinations into real ones and takes the same value at $s(tx)$ and
$t(sx)$. The family must have enough functions to keep $sx$ and $tx$ at distance
one, but few enough that $s$ and $t$ do not increase distances. The second
condition involves the distance being defined, so we impose it in stages, each
using the distance of the stage before, and pass to the limit. The difficulty is
that a function $f$ in the family cannot be chosen freely on the expressions $sy$
and $ty$. Since $f(t(sw))=f(s(tw))$, its values on the expressions $sy$ already fix
its value at every $t(sw)$. The main step,
Lemma~\ref{lem:copy}, shows that at every stage $sx$ and $tx$ are at distance
one for every expression $x$. For a given $x$, the proof looks for a function
$f$ in the family with $f(sx)=0$ and $f(tx)=1$. It takes $f(sy)$ to be the distance
from $x$ to $y$ at the stage before, and then chooses the values $f(ty)$ by an
explicit formula, to agree with the values already fixed.

Goebel \cite[Problem~16]{Goebel} wrote in 2012 that Baillon had raised the
question ``around 40 years ago''. Kirk, Martinez Ya\~nez and Shin \cite{KMS}
credited it to Baillon in 1998 as a ``long standing open question'', and Goebel
and Kirk call it ``a fundamental open question''. Kirk
\cite[Problem~11]{KirkRetrospective} stated it again in 2015, in a list of
problems followed by a reference to Goebel's paper on examples for commuting
mappings \cite{GoebelExamples}, and Kirk and Shahzad
\cite[Problem~9]{KirkShahzad} called it long-standing and open in 2019, also in a
more general metric setting.

Besides the affine case, positive results are known under other assumptions. Goebel
\cite{Goebel} also notes that in a strictly convex space the fixed point sets of both
maps are convex, and that the answer is affirmative when at least one of these sets is
nonempty. Kirk
\cite[Theorem~10]{Kirk} assumes that one of the maps satisfies an almost convexity
condition: how far it moves a point of a segment is bounded in terms of how far it
moves the endpoints. Wi\'snicki's partial answer to Baillon's question
\cite[Corollary~3.3]{Wisnicki}, restated by Kirk \cite[Theorem~11]{Kirk}, assumes
that when one of the maps is extended to a nonstandard hull of $K$, or in Kirk's
version to an ultrapower of $K$, its fixed point set there is the image of a nonexpansive retraction. This holds when that map is
rotative, for instance periodic \cite[Proposition~3.4]{Wisnicki}.
Motivated by the question, Wi\'snicki \cite{WisnickiHulls} later studied fixed point
sets of nonexpansive maps in ultrapowers.

Khamsi, Lin and Sine \cite[Theorem~10]{KLS} proved that a finite commuting
family of nonexpansive maps with bounded orbits has common $\eps$-approximate
fixed points for every $\eps>0$ when the domain is a hyperconvex space, that is, a
metric space in which every family of closed balls has a common point whenever the
distance between any two of the centers is at most the sum of the corresponding radii.
By a result of Baillon that they use, a commuting
family of nonexpansive maps that leaves a bounded hyperconvex set invariant
has a common fixed point. They also showed that finiteness is needed, since the
powers of an affine isometry of $\ell_\infty$ due to Prus have no common
$\eps$-approximate fixed point for any $\eps<1$. This example
uses infinitely many maps and an unbounded domain, while the question above concerns
two maps and a bounded domain.

The question asks for an approximate version of a theorem of Bruck
\cite[Theorem~1]{Bruck} on exact common fixed points. Let $C$ be a
nonempty closed convex subset of a Banach space, and let $C$ be weakly compact, or
bounded and separable. Suppose that every nonexpansive self-map of $C$ has a fixed point in
each nonempty closed convex subset of $C$ that it maps into itself. Then, by Bruck's
theorem, every commuting family of nonexpansive self-maps of $C$ has a common fixed
point. Kirk and Sims \cite[Theorem~1]{KirkSims} proved that a countable commuting
family of isometric embeddings of a nonempty bounded closed convex subset of a
superreflexive space into itself has a common fixed point, and credit Khamsi with
the observation that countability is not needed. A preprint \cite{OpenAI} that has
not been refereed uses Bruck's theorem to claim a common fixed point for every
commuting family of nonexpansive self-maps of a nonempty bounded closed convex
subset of a real reflexive space. Without an assumption on the
space, commuting maps need not have a common fixed point. Schechtman
\cite[Theorem~1]{Schechtman} constructed two commuting isometric embeddings of
a weakly compact convex subset of $L^1$ such that each has a fixed point but
their composition has none. Goebel \cite[Example~1]{Goebel} gives two commuting
isometric embeddings with disjoint fixed point sets, where one map moves some
fixed points of the other by arbitrarily little.

\section{Formal expressions and their distances}\label{sec:coordinates}

The set $K$ will be the closure of a set of points $e_x$ indexed by formal
expressions $x$, and $S$ and $T$ will send $e_x$ to $e_{sx}$ and $e_{tx}$.
The distance on expressions is defined by families of functions from
expressions to $[0,1]$.

Let $X$ consist of finite expressions generated from one symbol $o$ by
two unary symbols $s,t$ and mixtures $m_{a,b}(x,y)$ for real
$a,b\ge0$ with $a+b=1$. The mixture $m_{a,b}(x,y)$ stands for the convex
combination $ax+by$. For example, $t(m_{1/2,1/2}(o,so))$ belongs to $X$.
Two expressions are equal only if they are written in
the same way, even for weights zero and one. In particular,
$s(m_{a,b}(x,y))$ and $m_{a,b}(sx,sy)$ are distinct.

For a nonempty compact family $\mathcal G\subset[0,1]^X$ in the product topology put
\[
  d_{\mathcal G}(x,y)=\max_{f\in\mathcal G}|f(x)-f(y)|.
\]
The maximum exists because $f\mapsto|f(x)-f(y)|$ is continuous on the
compact set $\mathcal G$. This defines a pseudometric bounded by one, since each absolute difference satisfies
the triangle inequality. Start with the whole cube $\mathcal H_0=[0,1]^X$, and
write $d_n=d_{\mathcal H_n}$. Define $\mathcal H_{n+1}$ to consist of all members $f$ of
the cube such that, for all $x,y,z\in X$ and all $a,b\ge0$ with
$a+b=1$,
\begin{equation}\label{eq:step}
\begin{aligned}
  f(m_{a,b}(x,y))&=a f(x)+b f(y),\\
  f(s(tz))&=f(t(sz)),\\
  |f(ux)-f(uy)|&\le d_n(x,y)\qquad (u=s,t).
\end{aligned}
\end{equation}
The first condition makes $f$ respect convex combinations, the second makes it
respect commutation, and the third, which uses the distance of the stage before,
ensures that $d_{n+1}(ux,uy)\le d_n(x,y)$.
Every $\mathcal H_n$ contains the zero function and is closed in the compact cube,
since each condition is an equation or a non-strict inequality between
finitely many values of $f$. The families decrease. Indeed, $\mathcal H_1\subset \mathcal H_0$, and $\mathcal H_n\subset \mathcal H_{n-1}$ implies
$d_n\le d_{n-1}$, hence $\mathcal H_{n+1}\subset \mathcal H_n$ by \eqref{eq:step}.

\section{The separation step}\label{sec:separation}

\begin{lemma}\label{lem:copy}
For all $n\ge0$ and $x,y\in X$,
\begin{align}
  d_n(sx,tx)&=1,\label{eq:apart}\\
  d_{n+1}(sx,sy)&=d_n(x,y)=d_{n+1}(tx,ty).\label{eq:copy}
\end{align}
\end{lemma}

\begin{proof}
We prove \eqref{eq:apart} together with
$d_n(sx,sy)=d_n(tx,ty)$ by induction on $n$. For $n=0$, any two
distinct expressions have distance one, since a member of the cube can take
the values zero and one on them. Both assertions follow, because
$x\mapsto sx$ and $x\mapsto tx$ are injective and have disjoint ranges.

Suppose the assertions hold for $n$, and write $d=d_n$. Fix
$p\in X$. We seek $f\in \mathcal H_{n+1}$ with $f(sy)=d(p,y)$ for every $y\in X$.
Commutation then forces $f(t(sw))=d(p,tw)$ for every $w\in X$, so
prescribing $f$ on the expressions $sy$ already determines it on some of
the expressions $ty$. The third condition in \eqref{eq:step} suggests the bounds
$d(p,tz)+d(sz,y)$, $z\in X$, for $f(ty)$, and $B$ below is their infimum, truncated at one.
To meet these constraints put
\[
  A(y)=d(p,y),\qquad
  B(y)=\min\left\{1,\inf_{z\in X}\bigl(d(p,tz)+d(sz,y)\bigr)\right\}.
\]
We will put $f(sy)=A(y)$ and $f(ty)=B(y)$. Commutation requires
$B(sw)=A(tw)$ for every $w\in X$, and to separate $sp$ from $tp$ we want
$B(p)=1$, since $A(p)=0$.
Both functions take values in $[0,1]$ and are $1$-Lipschitz for $d$.
Indeed, by the triangle inequality, changing $y$ to $y'$ changes
$A(y)$ and each term inside the infimum by at most $d(y,y')$. The
same bound holds after taking the infimum over the nonempty set $X$
and truncating at one.

For any $w,z\in X$, the induction hypothesis $d(sz,sw)=d(tz,tw)$ gives
\[
  d(p,tz)+d(sz,sw)=d(p,tz)+d(tz,tw)\ge d(p,tw).
\]
Equality holds at $z=w$, and $d(p,tw)\le1$, so $B(sw)=A(tw)$. For the second
requirement, every $z\in X$ satisfies
\[
  d(p,tz)+d(sz,p)\ge d(sz,tz)=1
\]
by \eqref{eq:apart} for $n$. Thus $B(p)=1$.

Define $f(o)=0$, $f(sy)=A(y)$ and $f(ty)=B(y)$, using the mixture
rule in \eqref{eq:step} recursively on every mixture. This defines a
function on all of $X$, since $A,B$ are already defined on $X$.
Convex combinations stay in $[0,1]$. The identity $A(tw)=B(sw)$
gives the commutation equation, and the Lipschitz bounds give the
remaining inequalities. Thus $f\in \mathcal H_{n+1}$.

Reading off its values at $sp,tp$ proves $d_{n+1}(sp,tp)=1$. At
$sp,sy$ the values of the same $f$ differ by $d(p,y)$, the largest
difference allowed by \eqref{eq:step}. Interchanging $s,t$ in the construction
realizes the same difference at $tp,ty$, since the induction
hypotheses are symmetric. This proves \eqref{eq:copy} for arbitrary
$p$ in place of $x$. In particular, $d_{n+1}(sx,sy)=d_{n+1}(tx,ty)$, which
completes the induction.
\end{proof}

\section{Passage to a closed convex set}\label{sec:domain}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\mathcal H=\bigcap_{n\ge0} \mathcal H_n$. It is compact and contains the zero
function. For
each pair $x,y\in X$ put $r=\inf_{n\ge0} d_n(x,y)$. The compact sets
\[
  \{f\in \mathcal H_n: |f(x)-f(y)|\ge r\}
\]
are nonempty, since the maximum defining $d_n(x,y)$ is attained and is at
least $r$. They are nested, so they have a common member. Hence $d_{\mathcal H}(x,y)\ge r$, and the reverse inequality
follows from $\mathcal H\subset \mathcal H_n$ for each $n$. Thus
$d_{\mathcal H}(x,y)=\inf_{n\ge0}d_n(x,y)$. Since $d_n(x,y)$ decreases with $n$, taking
infima over $n$ in Lemma~\ref{lem:copy} gives
\begin{equation}\label{eq:limit}
  d_{\mathcal H}(sx,sy)=d_{\mathcal H}(tx,ty)=d_{\mathcal H}(x,y),\qquad d_{\mathcal H}(sx,tx)=1.
\end{equation}

Use the real Banach space $E=C(\mathcal H,\R)$ with the supremum norm.
Map $x$ to the evaluation $e_x(f)=f(x)$. This is continuous in $f$,
and $\norm{e_x-e_y}=d_{\mathcal H}(x,y)$. The image $D=\{e_x:x\in X\}$ contains
$e_o$ and lies in the unit ball. Since $\mathcal H\subset \mathcal H_1$, we have
\[
  e_{m_{a,b}(x,y)}=a e_x+b e_y,\qquad e_{s(tx)}=e_{t(sx)}.
\]
The first identity makes $D$ convex. Define
\[
  S e_x=e_{sx},\qquad T e_x=e_{tx}.
\]
If $e_x=e_y$, then $d_{\mathcal H}(x,y)=0$, so \eqref{eq:limit} gives
$e_{sx}=e_{sy}$ and $e_{tx}=e_{ty}$. Thus both maps are well defined
on $D$. They commute by the second evaluation identity, and
\eqref{eq:limit} gives distance preservation and \eqref{eq:gap} on $D$.

Take $K=\overline D$. It is nonempty, bounded, closed and convex.
Each map extends to a self-map of $K$ by taking limits of
images of sequences from $D$. Indeed, the images are Cauchy, $K$ is
complete, and sequences with the same limit have images at distances
tending to zero. Distance preservation and \eqref{eq:gap} pass to
the limit. The continuous compositions $ST$ and $TS$ agree on the
dense subset $D$, hence on $K$. Finally, pairwise distances in $D$
are at most one by the bound on $d_{\mathcal H}$, so the same holds on $K$.
By \eqref{eq:gap} the diameter of $K$ is exactly one.

By \eqref{eq:gap} and the triangle inequality,
\[
  1=\norm{Sx-Tx}\le\norm{x-Sx}+\norm{x-Tx}\qquad(x\in K).
\]
Hence $\max\{\norm{x-Sx},\norm{x-Tx}\}\ge1/2$, and
$F_\eps(S)\cap F_\eps(T)=\varnothing$ for every $\eps<1/2$.
\end{proof}

\begin{corollary}\label{cor:question}
There are a nonempty bounded closed convex subset $K$ of a real Banach
space, commuting nonexpansive maps $S,T\colon K\to K$ and $\eps>0$ such
that $F_\eps(S)\cap F_\eps(T)=\varnothing$.
\end{corollary}

\begin{proof}
Isometric embeddings are nonexpansive, so the maps of
Theorem~\ref{thm:main} have this property whenever $0<\eps<1/2$.
\end{proof}

\section{Formal verification}\label{sec:formal}

Theorem~\ref{thm:main} is proved in the proof assistant Lean~4, using its
library Mathlib, as
\texttt{Baillon.main}, whose statement is as follows.

\medskip
\noindent\begin{minipage}{\linewidth}
\small
\begin{verbatim}
∃ (E : Type) (_ : NormedAddCommGroup E) (_ : NormedSpace ℝ E)
  (_ : CompleteSpace E) (K : Set E),
  K.Nonempty ∧ Bornology.IsBounded K ∧ IsClosed K ∧ Convex ℝ K ∧
  Metric.diam K = 1 ∧
  ∃ S T : K → K, Isometry S ∧ Isometry T ∧ Function.Commute S T ∧
    (∀ x, dist (S x) (T x) = 1) ∧
    (∀ x, 1/2 ≤ max (dist x (S x)) (dist x (T x))) ∧
    ∀ ε < (1/2 : ℝ), ¬ ∃ x, dist x (S x) ≤ ε ∧ dist x (T x) ≤ ε
\end{verbatim}
\end{minipage}
\medskip

\noindent Here \texttt{Isometry} means that distances are preserved. The
map need not be onto. The condition \texttt{Function.Commute} means $STx=TSx$ for all
$x\in K$. Corollary~\ref{cor:question} is
\texttt{Baillon.kirk\_question\_one}, stated as the negation of Kirk's
Question~1 for real Banach spaces. Since the question is asked for every Banach
space, a real example answers it. Lemma~\ref{lem:copy} is
\texttt{Baillon.separation}. The results of other authors described in the
introduction are cited and are not formalized.

The
\href{https://github.com/6/clank-lab/tree/commuting-isometries-v1/results/commuting-isometries}{accompanying
source} contains the Lean files and build instructions.

\end{document}